\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Cat}{\mathsf{Cat}}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\Fl}{\operatorname{Fl}}

\newcommand{\Winf}{W_{\infty}}
\newcommand{\Wpi}{W_{\pi}}
\newcommand{\Wtor}{W_{\mathrm{tor}}}
\newcommand{\Wfin}{W_{\mathrm{fin}}}
\newcommand{\Wctbl}{W_{\mathrm{ctbl}}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\colim}{\operatorname*{colim}}

\newcommand{\Pione}{\Pi_1}

\title{Weak fundamental localizers are fundamental exactly when\newline
gluing and filtered colimits hold}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max\\
Claude Fable 5.2 (Anthropic) at effort max
\end{tabular}}
\date{11 December 2026}
\hypersetup{
pdftitle={Weak fundamental localizers are fundamental exactly when gluing and filtered colimits hold},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max; Claude Fable 5.2 (Anthropic) at effort max}}

\begin{document}
\maketitle

\begin{abstract}
A weak fundamental localizer of small categories is a fundamental localizer if and only if
it is stable under gluing along Mayer--Vietoris squares and under small filtered colimits.
Gluing alone implies strong saturation.
Our proof combines Cisinski's correspondence between fundamental localizers and simplicial
localizers with R\u{a}dulescu-Banu's saturation theorem for precofibration categories.
Both stability hypotheses are necessary, even for strongly saturated accessible classes:
we give one such class satisfying filtered-colimit stability but not gluing, and another
satisfying gluing but not sequential-colimit stability.
A further example shows that sequential-colimit stability cannot replace filtered-colimit
stability in the characterization.
This answers Maltsiniotis's question separating weak from fundamental localizers and shows
that Grothendieck's Corollaire~7.7.2 holds without its accessibility hypothesis, while weak
fundamental localizers need not be fundamental even when their aspherical categories are
exactly the weakly contractible ones.
\end{abstract}

\section{Introduction}\label{sec:intro}

Does the absolute form of Quillen's Theorem~A imply its relative form for a class of
functors between small categories? In the terminology of Maltsiniotis, this asks whether
every weak fundamental localizer is fundamental. Maltsiniotis explicitly recorded that no
example separating the two notions was known \cite[author preprint, Remark~1.3, p.~6]{Mal12}.
We construct such examples and characterize the two stability conditions that recover the
relative axiom: gluing along Mayer--Vietoris squares and stability under small filtered
colimits. The examples distinguish these conditions even in the presence of strong
saturation and accessibility.

The distinction also occurs in Chapter~XVI of Grothendieck's \emph{Les D\'erivateurs}.
His literal localizer axioms use the absolute form, Loc~(3), whereas the relative form is
Loc~(3~bis) \cite[XVI, pp.~1--2]{Der}. Corollaire~7.7.2 asserts that gluing, filtered-colimit
stability and accessibility imply both strong saturation and the relative axiom
\cite[XVI, p.~55, manuscript p.~118]{Der}. Footnote~55 observes that its argument identifies
the class with a derivator localizer using a result that already assumes the relative
axiom; footnote~56 doubts the conclusion. Theorem~B below proves the conclusion by a
different route and removes accessibility. The corollary itself is true. The counterexamples
apply when one of the two remaining stability hypotheses is omitted.

The positive argument starts from Cisinski's correspondence between fundamental localizers
and localizers of simplicial sets \cite[Th.~4.2.15 and Rem.~4.2.16, p.~186]{Cis06}.
His weak-localizer minimality theorem \cite[Th.~6.1.18, p.~242]{Cis06} supplies all weak homotopy
equivalences; it does not identify every weak localizer with a fundamental one. A
mapping-cylinder construction turns the gluing axiom into simplicial pushout stability.
R\u{a}dulescu-Banu's saturation theorem for precofibration categories then gives strong
saturation \cite[Th.~7.2.7, p.~92]{RB09}. Filtered colimits supply the limit stages of transfinite
composition, so Cisinski's correspondence applies without using the relative axiom in
advance. The separating constructions provide the sharpness of this source-derived criterion.

\subsection{The axioms}\label{subsec:axioms}

$\Cat$ is the category of small categories and $\Fl(\Cat)$ its class of arrows. For a
functor $u\colon A\to B$ and an object $b$ of $B$, $A/b$ is the category of pairs $(a,\beta)$
with $a$ in $A$ and $\beta\colon u(a)\to b$. For a functor $p\colon X\to S$ and $s$ in $S$
we write $X/s$ for the corresponding comma category, and for a functor $u\colon X\to Y$ over
$S$ we write $u/s\colon X/s\to Y/s$. $BA$ denotes the classifying space $|NA|$, and $\Winf$
the class of functors $u$ such that $Bu$ is a weak homotopy equivalence. Let
$W\subseteq\Fl(\Cat)$. A small category $A$ is \emph{$W$-aspherical} if $A\to e$ lies in
$W$, where $e$ is the final category. The axioms are those of \cite[XVI]{Der}.
\begin{itemize}[leftmargin=5.8em,labelwidth=5.3em,labelsep=0.5em,align=left]
\item[Loc (1)] \emph{(Moderate saturation.)} (a) Isomorphisms lie in $W$; (b) if two of
$f$, $g$, $gf$ lie in $W$, so does the third; (c) if $gf$ and $fg$ lie in $W$, so do $f$ and
$g$.
\item[Loc (1 bis)] Loc~(1), and $W$ is closed under retracts in the category of arrows.
\item[Loc (1 ter)] \emph{(Strong saturation.)} A functor lies in $W$ as soon as its image in
the localization $\Cat[W^{-1}]$ is invertible.
\item[Loc (2)] Every small category with a final object is $W$-aspherical.
\item[Loc (3)] \emph{(Quillen's Theorem~A, absolute form.)} If $u\colon A\to B$ is such that $A/b$ is
$W$-aspherical for every object $b$ of $B$, then $u\in W$.
\item[Loc (3 bis)] \emph{(Quillen's Theorem~A, relative form.)} If $u\colon X\to Y$ is a functor over a small
category $S$ and $u/s\in W$ for every object $s$ of $S$, then $u\in W$.
\end{itemize}
Loc~(1~ter) implies Loc~(1~bis), which implies Loc~(1). A class is \emph{weakly saturated}
\cite[1.4.12, p.~56]{Cis06} if it contains the identities, satisfies two out of three, and contains
$i$ (hence $r$) whenever $ri=1$ and $ir\in W$; by Loc~(1)(c) applied to $f=i$, $g=r$, every
class satisfying Loc~(1) is weakly saturated.

A \emph{Mayer--Vietoris square}, or \emph{MV square}, is a small category $X$ with two full
subcategories $X_1$, $X_2$ that are sieves (an arrow whose target lies in $X_k$ has its
source in $X_k$) and whose objects together exhaust $X$; we put $X_0=X_1\cap X_2$.
\begin{itemize}[leftmargin=5.8em,labelwidth=5.3em,labelsep=0.5em,align=left]
\item[Loc ($6'$a)] \emph{(Gluing.)} For every MV square, if the inclusion $X_0\to X_1$ lies in
$W$, so does the inclusion $X_2\to X$.
\item[Loc (8)] \emph{(Filtered colimits.)} For every small filtered category $I$ and every
functor $I\to\Fl(\Cat)$, $i\mapsto(u_i\colon A_i\to B_i)$, with all $u_i$ in $W$, the
functor $\colim_i A_i\to\colim_i B_i$ lies in $W$ (for any choice of the colimits). \emph{Loc (8 bis)} is the case
$I=\N$.
\item[Loc (9)] \emph{(Accessibility.)} $W$ is an accessible full subcategory of the category of
arrows of $\Cat$.
\end{itemize}
Grothendieck's MV squares are formed with \emph{ouverts} \cite[XVI, pp.~12--13]{Der}. Under Loc~(1),
(2), (3) one has $f\in W$ if and only if $f^{\circ}\in W$, where $f^{\circ}$ is the functor
between opposite categories \cite[XVI, Rappel~1]{Der}, and the same holds for every weak
fundamental localizer \cite[Prop.~1.1.21, p.~25]{Mal05}; since passing to opposite categories
exchanges sieves and cosieves, Loc~($6'$a) has the same meaning in either convention for every
weak fundamental localizer. We shall verify Loc~(9) in the following form: for $\kappa=\aleph_1$,
$W$ is closed under $\kappa$-filtered colimits in $\Fl(\Cat)$, and every member of $W$ is the
$\kappa$-filtered union of its sub-functors that lie in $W$ and are functors between
countable categories. Since a functor between countable categories is an $\aleph_1$-presentable
object of $\Fl(\Cat)$, hence of $W$, and there is only a set of them up to isomorphism, this
makes $W$ an $\aleph_1$-accessible full subcategory, closed under $\aleph_1$-filtered colimits.
This is what Loc~(9) asks. By \cite[XVI, 5.2]{Der} a part of $\Fl(\Cat)$ is accessible in the
sense of Chapter~XVIII of the manuscript: it is closed under isomorphism, the full subcategory
it defines is accessible, that is, equivalent to a category of ind-objects of a small category,
and its inclusion is an accessible functor \cite[D\'ef.~4.13.1 and~4.8.7]{DerXVIII}. For a
class satisfying Loc~(8), the existence of the countable sub-functors is the criterion of
\cite[XVI, Cor.~5.3.2]{Der} for $\pi=\aleph_0$.

\begin{definition}\label{def:localizers}
A \emph{weak fundamental localizer} is a weakly saturated class $W\subseteq\Fl(\Cat)$
satisfying Loc~(2) and Loc~(3) \cite[1.1.2, p.~19]{Mal05}, \cite[6.1.12, p.~240]{Cis06}. A
\emph{fundamental localizer} is a weakly saturated class satisfying Loc~(2) and Loc~(3~bis)
\cite[D\'ef.~3.3.2]{Cis06}.
\end{definition}

Taking $Y=S$ in Loc~(3~bis) gives Loc~(3) (the comma categories $S/s$ have final objects), so
every fundamental localizer is a weak fundamental localizer \cite[6.1.12, p.~240]{Cis06}. A localiseur
fondamental in the sense of \cite[XVI, D\'ef.~1.1]{Der} is a weak fundamental localizer that
satisfies Loc~(1).

\subsection{Results}\label{subsec:results}

For a functor $u\colon A\to B$ consider the following conditions.
\begin{itemize}[leftmargin=3.6em,labelwidth=3.1em,labelsep=0.5em,align=left]
\item[($\pi$)] $\pi_0(u)$ is bijective, and $u\in\Winf$ if $A$ is connected.
\item[(tor)] $\Pione(Bu)$ is an equivalence of fundamental groupoids, $H_n(Bu;\Z)$ is an
isomorphism for every $n\ge3$, $H_2(Bu;\Q)$ is an isomorphism, and $Bu$ induces an
isomorphism of the torsion subgroups $\Tor H_2(BA;\Z)\to\Tor H_2(BB;\Z)$.
\item[(fin)] $\Pione(Bu)$ is an equivalence, $H_*(Bu;\Z)$ is an isomorphism, and $Bu$
restricts to a weak homotopy equivalence on all but finitely many connected components of
$BA$.
\end{itemize}
Let $\Wpi$, $\Wtor$, $\Wfin$ be the classes of functors between small categories
satisfying ($\pi$), (tor), (fin) respectively.

\begin{theoremA}
Each of the classes $\Wpi$, $\Wtor$, $\Wfin$ satisfies Loc~\textup{(1)},
\textup{(2)} and \textup{(3)}; it is therefore a weak fundamental localizer, and a localiseur
fondamental in the sense of \cite[XVI, D\'ef.~1.1]{Der}. None of them satisfies
Loc~\textup{(3~bis)}, so none is a fundamental localizer. For each of them the aspherical
categories are exactly the weakly contractible categories. Moreover:
\begin{enumerate}
\item[(a)] $\Wpi$ satisfies neither Loc~\textup{(1~bis)} nor Loc~\textup{(8~bis)}. Loc~\textup{(3~bis)} fails for the projection $E\times BC_2\to E$ over
$BC_2$, where $E$ is the groupoid with two objects and exactly one arrow between any two
objects, mapped to $BC_2$ as the translation groupoid of the group $C_2$ of order two.
\item[(b)] $\Wtor$ is strongly saturated and satisfies Loc~\textup{(8)} and
Loc~\textup{(9)}; it does not satisfy Loc~\textup{($6'$a)}. Loc~\textup{(3~bis)} fails over the
ordered set $\{0<1,\ 0<2\}$, for an order-preserving map from an ordered set with $77$
elements to one with $53$.
\item[(c)] $\Wfin$ is strongly saturated and satisfies Loc~\textup{($6'$a)} and
Loc~\textup{(9)}; it does not satisfy Loc~\textup{(8~bis)}. Loc~\textup{(3~bis)} fails over the
discrete category $\N$, for a coproduct of copies of one functor between finite categories
with $2$ and $58$ objects.
\end{enumerate}
\end{theoremA}

\begin{theoremB}
Let $W$ be a weak fundamental localizer.
\begin{enumerate}
\item[(i)] If $W$ satisfies Loc~\textup{($6'$a)}, then $W$ is strongly saturated.
\item[(ii)] $W$ is a fundamental localizer if and only if it satisfies Loc~\textup{($6'$a)}
and Loc~\textup{(8)}.
\end{enumerate}
\end{theoremB}

Theorem~A(b) and~(c) show that neither hypothesis in Theorem~B(ii) can be omitted,
even if strong saturation and accessibility are imposed. Proposition~\ref{prop:ctbl}
strengthens the second separation: gluing and sequential-colimit stability together still
do not imply the relative axiom. Every class satisfying Grothendieck's literal Loc~(1),
(2), (3) is a weak fundamental localizer, so Theorem~B also gives the stated strengthening
of Corollaire~7.7.2.

\subsection{Proof outline}

For the examples, the absolute axiom sees only the aspherical categories. If these are
exactly the weakly contractible categories and the class contains $\Winf$, Quillen's
Theorem~A supplies Loc~(3) (Lemma~\ref{lem:absolute}). The relative axiom imposes additional
closure properties. The component class forgets the homotopy type of disconnected
categories, and an explicit groupoid construction over $BC_2$ exposes this loss. The
torsion class accepts the degree-two map of a $2$-sphere but rejects its cofibre, whose
second homology is $\Z/2$. The finite-bad-component class accepts a fixed map that is an
isomorphism on the fundamental groupoid and integral homology but not a weak equivalence;
an infinite coproduct then violates the relative axiom. Its finite witness models the
inclusion of a circle into the mapping torus of a degree-two self-map of a $2$-sphere.

Theorem~B uses $V=\{f\text{ in }\sSet:\Delta/f\in W\}$, where $\Delta/X$ is the category
of simplices. Two out of three and the inclusion of trivial fibrations follow from
$W\supseteq\Winf$. Gluing gives pushout stability by replacing one leg with its mapping
cylinder; this is enough for the precofibration saturation theorem. Filtered-colimit
stability supplies the limit stages of transfinite compositions. These are exactly the
remaining axioms of a simplicial localizer. The last-vertex comparison
$\Delta/NA\to A$ identifies the resulting fundamental localizer with $W$.

\section{Preliminaries}\label{sec:prelim}

This section gives the tools shared by the examples and the proof of Theorem~B.

\begin{lemma}\label{lem:absolute}
Let $W$ be a weakly saturated class with $\Winf\subseteq W$ whose aspherical categories are
weakly contractible. Then $W$ satisfies Loc~\textup{(2)} and Loc~\textup{(3)}, so it is a weak
fundamental localizer, and its aspherical categories are exactly the weakly contractible
categories.
\end{lemma}

\begin{proof}
A category with a final object has a contractible classifying space \cite[\S1, Corollary~2 of Proposition~2]{Qui73},
so $A\to e$ lies in $\Winf\subseteq W$; this is Loc~(2), and the same argument shows that
every weakly contractible category is $W$-aspherical. If $u\colon A\to B$ has $W$-aspherical
comma categories $A/b$, these are weakly contractible by hypothesis, and Quillen's Theorem~A
\cite[\S1, Th.~A]{Qui73}, in its dual formulation for the comma categories $A/b$, which Quillen
states right after the theorem, shows that
$u\in\Winf\subseteq W$. This is Loc~(3).
\end{proof}

\begin{lemma}\label{lem:inverse-image}
Let $F\colon\Cat\to\mathcal D$ be a functor to any category, and let $W$ be the class of
functors $u$ such that $F(u)$ is invertible. Then $W$ is strongly saturated; in particular it
satisfies Loc~\textup{(1~bis)} and is weakly saturated.
\end{lemma}

\begin{proof}
$F$ inverts $W$, so it factors as $F=\bar F\gamma$ through the localization
$\gamma\colon\Cat\to\Cat[W^{-1}]$ (formed if necessary in a larger universe). If $\gamma(u)$
is invertible, so is $F(u)=\bar F(\gamma(u))$, and $u\in W$. A strongly saturated class
satisfies Loc~(1~bis), because $\gamma$ sends a retract of an arrow with invertible image to
an arrow with invertible image.
\end{proof}

For a functor $D\colon J\to\Cat$ the \emph{Grothendieck construction} $\int_JD$ (see Grothendieck \cite{SGA1} and, for its homotopy-colimit property, Thomason \cite{Tho79}) has as
objects the pairs $(j,x)$ with $x$ in $D(j)$, and as arrows $(j,x)\to(j',x')$ the pairs
$(\alpha,\varphi)$ with $\alpha\colon j\to j'$ and $\varphi\colon D(\alpha)x\to x'$; it comes
with the projection to $J$. A natural transformation $\phi\colon D\to D'$ induces a functor
$\int\phi\colon\int_JD\to\int_JD'$ over $J$.

\begin{lemma}\label{lem:grothendieck}
For every object $j$ of $J$ the functor
$\mathrm{ev}_j\colon(\int_JD)/j\to D(j)$, $\bigl((j',x),\alpha\colon j'\to j\bigr)\mapsto
D(\alpha)x$, is left adjoint to $x\mapsto((j,x),\id_j)$, and $\mathrm{ev}_j\circ(\int\phi)/j=
\phi_j\circ\mathrm{ev}_j$. Consequently, if $W\supseteq\Winf$ satisfies two out of three, then
$(\int\phi)/j\in W$ if and only if $\phi_j\in W$.
\end{lemma}

\begin{proof}
An arrow from $((j',x),\alpha)$ to $((j,y),\id_j)$ in $(\int_JD)/j$ is an arrow
$(\gamma,\psi)$ of $\int_JD$ with $\id_j\circ\gamma=\alpha$; it is therefore determined by an
arrow $\psi\colon D(\alpha)x\to y$ of $D(j)$, naturally in both variables. The second
formula is immediate. A functor with an adjoint lies in $\Winf$ \cite[\S1, Corollary~1 of Proposition~2]{Qui73}, and
the last assertion follows by two out of three.
\end{proof}

Two special cases recur. For a functor $f\colon A\to B$, the \emph{collage} $M_f$ is the
Grothendieck construction over the ordered set $\{0<1\}$ of the diagram $f$: its objects are
those of $A$ and of $B$, with the arrows of $A$ and $B$, arrows $a\to b$ given by the arrows
$f(a)\to b$ of $B$, and no arrows from $B$ to $A$. $A$ is a sieve in $M_f$. The functor
$r\colon M_f\to B$ that is $f$ on $A$ and the identity on $B$ is left adjoint to the inclusion
of $B$, and $r$ restricted to $A$ is $f$; hence for $W\supseteq\Winf$ with two out of three,
the inclusion $A\to M_f$ lies in $W$ if and only if $f$ does. For a span
$B\xleftarrow{f}A\xrightarrow{g}C$, the \emph{double collage} is the Grothendieck construction
over $J=\{0<1,\ 0<2\}$; it is the union of $M_f$ and $M_g$ along $A$, with no arrows between
$B$ and $C$.

\begin{lemma}\label{lem:mv}
For an MV square $X=X_1\cup X_2$, the nerve $NX$ is the union of the simplicial subsets
$NX_1$ and $NX_2$, with intersection $NX_0$. Consequently $BX$ is the homotopy pushout of
$BX_1\leftarrow BX_0\to BX_2$, and $\pi_0(BX)$ is the pushout of the sets $\pi_0(BX_k)$. In a
double collage $P$ of $B\xleftarrow{f}A\xrightarrow{g}C$, the collages $M_f$ and $M_g$ form an
MV square with intersection $A$, and $BP$ is homotopy equivalent to the homotopy pushout of
$BB\xleftarrow{Bf}BA\xrightarrow{Bg}BC$.
\end{lemma}

\begin{proof}
A simplex of $NX$ is a chain $x_0\to\dots\to x_n$; its last object lies in $X_1$ or $X_2$, and
since these are sieves and full, the whole chain lies there. A chain lying in both lies in
$X_0$. The realization of a union of two simplicial subsets is a union of two subcomplexes, hence
a homotopy pushout. For the double collage, the full subcategories $M_f$ (objects of $A$ and
$B$) and $M_g$ (objects of $A$ and $C$) are sieves, they exhaust $P$, and they meet in $A$. The
retractions $r\colon M_f\to B$ and $M_g\to C$ are weak equivalences restricting to $f$ and
$g$ on $A$, so the homotopy pushout of $BM_f\leftarrow BA\to BM_g$ is that of
$BB\leftarrow BA\to BC$ (a special case of Thomason's homotopy colimit theorem \cite{Tho79}).
\end{proof}

\begin{lemma}\label{lem:retracts}
A class $W$ satisfying Loc~\textup{(8~bis)} is closed under retracts in the category of
arrows of $\Cat$ \textup{(compare \cite[author preprint, \S1.4, p.~6]{Mal12})}.
\end{lemma}

\begin{proof}
Let $f$ be a retract of $g\in W$ in the category of arrows, with $s\colon f\to g$ and
$r\colon g\to f$ such that $rs=\id_f$, and let $e=sr$. The sequence
$g\xrightarrow{e}g\xrightarrow{e}g\to\cdots$ has colimit $f$, with the maps $r$ as colimit
cone: $re=r$; and if maps $c_n\colon g\to Z$ satisfy $c_{n+1}e=c_n$, then
$c_ne=c_{n+1}ee=c_{n+1}e=c_n$, so all $c_n$ are equal to $c_0$, and $c_0s$ is the unique map
$\varphi$ with $\varphi r=c_0$ (indeed $c_0sr=c_0e=c_0$, and $\varphi=\varphi rs$). Loc~(8~bis)
gives $f\in W$.
\end{proof}

\section{Separating classes}\label{sec:examples}

This section proves Theorem~A, one class at a time; for the strong saturation of $\Wfin$ it
uses Theorem~B(i), proved in Section~\ref{sec:positive} independently of this section.

\subsection{Components: the class \texorpdfstring{$\Wpi$}{W pi}}\label{subsec:wpi}

\emph{Loc (1).} Isomorphisms satisfy ($\pi$). If two of $f$, $g$, $gf$ satisfy ($\pi$), then
all three are bijective on components, so the three categories involved have the same number
of components. If that number is not $1$ nothing more is required; if it is $1$, two of the
three functors lie in $\Winf$, and so does the third. If $gf$ and $fg$ satisfy ($\pi$), then
$\pi_0(f)$ and $\pi_0(g)$ are bijective; if the categories are connected, $Bf$ has a left
inverse $(Bgf)^{-1}Bg$ and a right inverse $Bg(Bfg)^{-1}$ in the homotopy category of spaces,
so $Bf$ is a homotopy equivalence of CW complexes; symmetrically so is $Bg$, and $f,g\in\Wpi$.

\emph{Loc (2), (3).} A functor $A\to e$ satisfies ($\pi$) exactly when $A$ is connected and
$BA$ is weakly contractible. Since $\Winf\subseteq\Wpi$, Lemma~\ref{lem:absolute} applies.

\emph{Loc (3 bis) fails.} Write $G=C_2=\{0,1\}$ additively, and let $C=BG$ be the category with
one object $c$ and endomorphisms $G$. Let $E$ be the groupoid with objects $x\in G$ and one
arrow $(x,g)\colon x\to x+g$ for each $g\in G$, composed by
$(x+g,h)\circ(x,g)=(x,g+h)$, and let $p\colon E\to C$ send $(x,g)$ to $g$. Let
$A=E\times BG$, let $u\colon A\to E$ be the projection, and regard $u$ as a functor over $C$
through $pu$ and $p$. The groupoid $E$ is connected with trivial automorphism groups, so $BE$
is contractible; $A$ is connected with automorphism group $G$, so $BA\simeq BG$ has
fundamental group $\Z/2$. Hence $u\notin\Winf$, and since $A$ is connected, $u\notin\Wpi$.

The comma category $E/c$ has as objects the pairs $(x,t)\in G\times G$, with $t\colon p(x)\to
c$, and an arrow $(x,g)$ from $(x,t)$ to $(x+g,t')$ exactly when $t'+g=t$. The sum $x+t$ is
invariant under arrows, and each of its two values is taken by two objects joined by exactly
one arrow in each direction. So $E/c$ has exactly two components, each equivalent to $e$. Since
$pu$ ignores the factor $BG$, $A/c=(E/c)\times BG$, and $u/c$ is the projection; both
categories have two components and $u/c$ is bijective on them. As $A/c$ is not connected,
$u/c\in\Wpi$. This is the only object of $C$, so the premise of Loc~(3~bis) holds while its
conclusion fails.

\emph{Loc (1 bis) and (8 bis) fail.} The functor $BG\to e$ is a retract, in the
category of arrows, of $BG\amalg e\to e\amalg e$ (collapse on the first summand, identity on
the second), using the inclusions of the first summands and the retractions sending the
added object to the unique object; the latter functor lies in $\Wpi$ because its source has two
components, the former does not. By Lemma~\ref{lem:retracts}, $\Wpi$ does not satisfy
Loc~(8~bis).

\subsection{Torsion: the class \texorpdfstring{$\Wtor$}{W tor}}\label{subsec:wtor}

\emph{Saturation and Loc (2), (3).} Each of the four conditions in (tor) asks that a functor
inverts $Bu$: the fundamental groupoid with values in the category of groupoids and
isomorphism classes of functors (where equivalences become isomorphisms), $H_n(-;\Z)$ for
$n\ge3$, $H_2(-;\Q)$, and $\Tor H_2(-;\Z)$. So $\Wtor$ is strongly saturated
(Lemma~\ref{lem:inverse-image}), and it contains $\Winf$. If $A\to e$ lies in $\Wtor$, then
$BA$ is non-empty, connected and simply connected, $H_n(BA)=0$ for $n\ge3$, and the group
$H=H_2(BA;\Z)$ satisfies $H\otimes\Q=0$ and $\Tor H=0$; the first says that $H$ is torsion, the
second then that $H=0$. So $BA$ is simply connected and acyclic, hence weakly contractible by
the Hurewicz theorem \cite[Th.~4.32]{Hat02}, and Lemma~\ref{lem:absolute} applies.

\emph{The witness.} Let $C_m$ be the polygon with vertices $0,\dots,m-1$ and edges
$\{i,i+1\}$ (indices mod $m$), and let $L_m=C_m*\{a,b\}$ be its suspension, a simplicial
$2$-sphere. The simplicial map $h\colon L_8\to L_4$, $i\mapsto i\bmod4$, $a\mapsto a$,
$b\mapsto b$, is injective on each simplex and has degree $2$: the fundamental cycle
$z_m=\sum_{i}\bigl([a,i,i+1]-[b,i,i+1]\bigr)$ satisfies $h_*z_8=2z_4$. Let $P$ and $Q$ be the
ordered sets of non-empty simplices of $L_8$ and $L_4$, with $50$ and $26$ elements, and
$f\colon P\to Q$ the map induced by $h$. The nerves of $P$ and $Q$ are the barycentric
subdivisions of the two spheres. The map of face posets induced by a simplicial map $g$ sends the
barycentre of each simplex to the barycentre of its image. On realizations it is homotopic to
$|g|$: a point of a simplex $\sigma$ is sent by both maps into the simplex $g(\sigma)$, and the
straight-line homotopy inside $g(\sigma)$ joins them (compare the Example after Theorem~A in
\cite[\S1]{Qui73}); $g$ need not be injective on simplices. So $Bf$ has degree $2$. Since both spheres are simply connected and torsion free and multiplication by $2$
is rationally invertible, $f\in\Wtor$.

Let $J=\{0<1,\ 0<2\}$ and consider the diagrams $D=(Q\xleftarrow{f}P\to e)$ and
$D'=(Q\xleftarrow{\id}Q\to e)$ on $J$, with the natural transformation
$\phi=(f,\id_Q,\id_e)\colon D\to D'$. The Grothendieck constructions are the double
collages: $\int_JD$ is the ordered set $P\amalg Q\amalg\{t\}$ with the orders of $P$ and $Q$,
$p<q$ when $f(p)\le q$, and $p<t$ for every $p\in P$; it has $77$ elements, and $\int_JD'$,
built in the same way from $\id_Q$, has $53$. By Lemma~\ref{lem:grothendieck} the comparisons
$(\int\phi)/j$ lie in $\Wtor$ for $j=0,1,2$, because $\phi_0=f$, $\phi_1=\id_Q$ and
$\phi_2=\id_e$ do. By Lemma~\ref{lem:mv}, $B\int_JD$ is the homotopy pushout of
$BQ\xleftarrow{Bf}BP\to\ast$, the cofibre of a map of degree $2$ of the $2$-sphere, whose
reduced homology is $\Z/2$ in degree $2$ and zero otherwise; $B\int_JD'$ is the cofibre of an
identity, which is contractible. So $\int\phi$ is not an isomorphism on $\Tor H_2$, and
$\int\phi\notin\Wtor$: Loc~(3~bis) fails.

\emph{Loc ($6'$a) fails.} In $\int_JD$, the sieves $X_1=P\cup Q$ (the collage $M_f$) and
$X_2=P\cup\{t\}$ form an MV square with $X_0=P$. The inclusion $P\to M_f$ lies in $\Wtor$, as
its composite with the retraction $M_f\to Q$ is $f$; but $X_2$ has a greatest element, so it is
contractible, while $H_2(B\int_JD)=\Z/2$. So $X_2\to\int_JD$ is not in $\Wtor$.

\emph{Loc (8).} The nerve commutes with filtered colimits, an $n$-simplex being a finite chain of
arrows. The realizations of simplicial sets then form a filtered colimit in which every compact
subset, in particular every image of a sphere or of a homotopy, comes from a finite simplicial
subset and hence from some stage; so homotopy groups and fundamental groupoids commute with
filtered colimits. Homology commutes with filtered colimits, filtered colimits of abelian groups
being exact. The torsion subgroup commutes with them as well: a class that is torsion in the
colimit is represented at some stage by an element $a$ with $na=0$ already at a later stage.
Finally a filtered colimit of equivalences of groupoids is an equivalence, since hom-sets and
objects of the colimit are colimits of those of the stages. So every condition in (tor) passes to
filtered colimits, and $\Wtor$ satisfies Loc~(8).

The accessibility argument below repeatedly adjoins finite witnesses to countable
subcategories. This keeps the construction countable while ensuring that every request
expressing one of the defining isomorphisms is eventually answered.

\emph{Loc (9).} Let $u\colon A\to B$ lie in $\Wtor$, and let $A'\subseteq A$ and $B'\subseteq B$
be countable subcategories with $u(A')\subseteq B'$. The conditions in (tor) for the
restriction $u'\colon A'\to B'$ are of the following kinds: every object of $B'$ is joined by a
path to an object $u(a)$; every path in $B'$ between objects $u(a_1)$, $u(a_2)$ is homotopic to
the image of a path in $A'$; a closed path in $A'$ whose image is homotopic to a constant path is itself
so; every integral cycle of $NB'$ in degree $n\ge3$ is homologous to the image of a cycle of
$NA'$, and every cycle of $NA'$ whose image bounds itself bounds; the same with rational
coefficients in degree $2$; and the same for torsion classes in degree $2$, where with a source
class we also record a chain showing that a multiple of it bounds. There are countably many such
requests, since $NA'$ and $NB'$ are countable. Because $u\in\Wtor$, each request has a witness in
$A$ or $B$, and each witness, a finite zigzag, a finite homotopy of zigzags or a finite chain,
uses finitely many arrows. Adjoin all of them to $A'$ and $B'$, close under composition and under
$u$, and repeat this countably many times. The union $u''$ is a functor between countable
categories; every request concerning $u''$ involves finitely many arrows, hence already arose at
a finite stage and was answered at the next one. So $u''\in\Wtor$. Hence the countable
sub-functors of $u$ lying in $\Wtor$ form an $\aleph_1$-filtered family with union $u$, and with
Loc~(8) this is the form of Loc~(9) stated in Section~\ref{subsec:axioms}.

\subsection{Finitely many bad components: the class \texorpdfstring{$\Wfin$}{W fin}}\label{subsec:wfin}

For $u\in\Wfin$ the map $\pi_0(Bu)$ is bijective, and we call a component $c$ of $BB$
\emph{bad} if $Bu$ is not a weak equivalence from the corresponding component of $BA$ to $c$;
the condition is that there are finitely many bad components.

\emph{Loc (1).} Fundamental groupoid equivalences and homology isomorphisms satisfy the
conditions of Loc~(1). If two of $f$, $g$, $gf$ lie in $\Wfin$, identify the components of the
three categories along the bijections; on each component two out of three holds for weak
equivalences, so the bad components of the third map are among those of the other two. If
$gf$ and $fg$ lie in $\Wfin$, then for every component $c$ of the source of $f$ such that
$c$ is not bad for $gf$ and $f(c)$ is not bad for $fg$, that is, for all but finitely many $c$, the maps
$A_c\to B_{f(c)}\to A_{gf(c)}\to B_{fgf(c)}$ have weak equivalences as composites of the first
two and of the last two, so all three are weak equivalences (two out of six for weak homotopy
equivalences, which holds since they are the maps inverted in the homotopy category). Hence
$f,g\in\Wfin$.

\emph{Loc (2), (3).} $\Winf\subseteq\Wfin$. If $A\to e$ lies in $\Wfin$, then $BA$ is
non-empty, connected, simply connected and acyclic, hence weakly contractible
\cite[Th.~4.32]{Hat02}; Lemma~\ref{lem:absolute} applies.

\emph{Loc ($6'$a).} Let $X=X_1\cup X_2$ be an MV square with $i\colon X_0\to X_1$ in $\Wfin$,
and $j\colon X_2\to X$. By Lemma~\ref{lem:mv} the square of classifying spaces is a homotopy
pushout. The van Kampen theorem for fundamental groupoids \cite[\S6.7]{Bro06} shows that
$\Pione(Bj)$ is an equivalence, a homotopy pushout of groupoids along an equivalence being an
equivalence; the Mayer--Vietoris sequences and the five lemma show that $Bj$ is a homology
isomorphism. Let $\bar S$ be the image in $\pi_0(BX)$ of the finite set of bad components of
$i$. For a component $c$ of $BX$ outside $\bar S$, restrict the whole square to the parts lying
over $c$; it is still a homotopy pushout, and its map from $BX_0$ to $BX_1$ is a disjoint union
of weak equivalences, so the map from $BX_2$ to $c$ is a weak equivalence. Hence the bad
components of $j$ lie in the finite set $\bar S$, and $j\in\Wfin$. By Theorem~B(i), $\Wfin$ is
strongly saturated.

The finite witness is a categorical model of a mapping torus. Its two sphere maps have
degrees one and two, so the mapping-torus homology agrees with that of a circle, while the
universal cover retains nonzero second homology.

\emph{The finite category.} Let $S_n=C_n*\{N,S\}$ be the suspension of the polygon $C_n$ of
Section~\ref{subsec:wtor}, and let $L$, $K$ be the ordered sets of non-empty simplices of
$S_6$ and $S_3$, with $38$ and $20$ elements. Let $u,v\colon S_6\to S_3$ be the simplicial maps
fixing the poles and sending the vertices $0,\dots,5$ of the polygon to $0,0,1,1,2,2$ and to
$0,1,2,0,1,2$ respectively; on the polygons they have degrees $1$ and $2$, and so do their
suspensions on $H_2$. Denote also by $u,v\colon L\to K$ the induced maps, a simplex going to
its image; as in Section~\ref{subsec:wtor}, $Bu$ and $Bv$ have degrees $1$ and $2$. Let $P$ be the category with the objects of $L$ and of $K$, the arrows of $L$ and of
$K$, and, for $a\in L$ and $b\in K$, the arrows
\[
\{(0,a,b): u(a)\subseteq b\}\ \amalg\ \{(1,a,b): v(a)\subseteq b\}
\]
from $a$ to $b$, composites with arrows of $L$ or $K$ keeping the label $0$ or $1$; there are
no arrows from $K$ to $L$. This is the Grothendieck construction of the pair $u,v$ over the
category with two objects and two parallel arrows; $P$ has $58$ objects and $518$ arrows. Let
$Q\subseteq P$ be the full subcategory on the two north poles $\{N\}\in L$ and $\{N\}\in K$: it has
two objects and two parallel arrows besides the identities, and $BQ$ is a circle. Let
$j\colon Q\to P$ be the inclusion.

A chain in $P$ passes at most once from $L$ to $K$, so $NP$ is the union of the nerves of the
two collages $M_u$ (label $0$) and $M_v$ (label $1$), which meet in $NL\amalg NK$. Hence $BP$ is
the homotopy coequalizer of $Bu,Bv\colon BL\rightrightarrows BK$, two maps of $2$-spheres of
degrees $1$ and $2$; as $Bu$ is a homotopy equivalence, $BP$ is homotopy equivalent to the
mapping torus $T$ of a self-map $\sigma$ of degree $2$ of $S^2$, and $BQ$ is the circle traced
by the fixed north pole, a section of $T\to S^1$. By van Kampen's theorem $\pi_1(T)=\Z$,
generated by this circle, so $Bj$ is an isomorphism on $\pi_1$. The Mayer--Vietoris sequence of
the mapping torus, $H_n(S^2)\xrightarrow{1-\sigma_*}H_n(S^2)\to H_n(T)\to H_{n-1}(S^2)
\xrightarrow{1-\sigma_*}H_{n-1}(S^2)$, with $1-\sigma_*=-1$ on $H_2$, gives $H_*(T)\cong
H_*(S^1)$, so $Bj$ is a homology isomorphism and $j$ satisfies the first two conditions of
(fin), with one component. But the universal cover of $T$ is the infinite mapping telescope of
$\cdots\xrightarrow{\sigma}S^2\xrightarrow{\sigma}S^2\xrightarrow{\sigma}\cdots$, which is simply
connected with $H_2=\colim(\Z\xrightarrow{2}\Z\xrightarrow{2}\cdots)=\Z[1/2]$; so
$\pi_2(BP)\cong\Z[1/2]\ne0=\pi_2(BQ)$, and $j$ is not a weak equivalence. Thus $j\in\Wfin$,
with exactly one bad component.

\emph{Loc (3 bis) and Loc (8 bis) fail.} Over the discrete category $\N$ consider
$\coprod_{n\in\N}j\colon\coprod_{n}Q\to\coprod_nP$, the $n$-th summands lying over $n$. The
comparison over $n$ is $j\in\Wfin$, but $\coprod_nj$ has infinitely many bad components, so it is
not in $\Wfin$. It is also the colimit of the sequence of finite coproducts $\coprod_{n<m}j$,
which lie in $\Wfin$.

\emph{Loc (9).} First, $\Wfin$ is closed under $\aleph_1$-filtered colimits. Let
$u=\colim_iu_i$ over an $\aleph_1$-filtered category, with $u_i\in\Wfin$. The first two
conditions of (fin) pass to the colimit as in Section~\ref{subsec:wtor}. If $u$ had infinitely
many bad components, choose countably many of them, and in each a based homotopy class
witnessing the failure, in some degree $n\ge2$: a non-zero class of the source mapped to zero,
or a class of the target outside the image. These countably many classes, with the null
homotopies of the first kind, come from one stage $i$. There the chosen components are still
distinct, a class of the first kind is still non-zero and still mapped to zero, and a class of
the second kind is still outside the image, since otherwise it would be in the image in the
colimit. So $u_i$ would have infinitely many bad components, which is impossible. Secondly, every
countable sub-functor of $u\in\Wfin$ lies in a countable sub-functor $u'$ that belongs to
$\Wfin$: run the construction of Section~\ref{subsec:wtor} with the requests of (fin) (the
fundamental groupoid and integral homology), with paths joining any two objects of the
sub-categories that lie in one component of $A$ or of $B$, and, on every component on which $u$
is a weak equivalence, with all requests on $\pi_n$, $n\ge2$. Then $\pi_0(u')$ is bijective,
each component of $B$ contains at most one component of $u'$, and $u'$ is a weak equivalence on
every component of $u'$ lying in a good component of $u$; so $u'$ has at most as many bad
components as $u$, and $u'\in\Wfin$. As for $\Wtor$, this is the form of Loc~(9) of
Section~\ref{subsec:axioms}. This completes the proof of Theorem~A.

\subsection{Countably many bad components: the class \texorpdfstring{$\Wctbl$}{W ctbl}}\label{subsec:wctbl}

Let $\Wctbl$ be the class of functors $u\colon A\to B$ such that $\Pione(Bu)$ is an
equivalence, $H_*(Bu;\Z)$ is an isomorphism, and $Bu$ restricts to a weak homotopy equivalence
on all but countably many connected components of $BA$; bad components are defined as in
Section~\ref{subsec:wfin}.

\begin{proposition}\label{prop:ctbl}
$\Wctbl$ satisfies Loc~\textup{(1)}, \textup{(2)}, \textup{(3)}; it is a strongly saturated weak
fundamental localizer that satisfies Loc~\textup{($6'$a)} and Loc~\textup{(8~bis)}, and it does
not satisfy Loc~\textup{(3~bis)}. So Loc~\textup{(8)} cannot be replaced by
Loc~\textup{(8~bis)} in Theorem~B\textup{(ii)}.
\end{proposition}

\begin{proof}
Loc~(1), (2), (3) and Loc~($6'$a) are proved word for word as for $\Wfin$ in
Section~\ref{subsec:wfin}, with ``countably many'' in place of ``finitely many'': a union of two
countable sets is countable, an aspherical category is simply connected and acyclic, and in
the proof of Loc~($6'$a) the set $\bar S$ is now countable. Strong saturation follows by
Theorem~B(i). For Loc~(8~bis) let $u=\colim_nu_n$ over $\N$, with $u_n\colon A_n\to B_n$ in
$\Wctbl$; the first two conditions pass to the colimit as in Section~\ref{subsec:wtor}. Let $c$
be a component of $BB$, where $B=\colim_nB_n$, into which no bad component of any $u_n$ maps.
The objects of $B_n$ lying over $c$ form a union $B_n^c$ of components of $B_n$, the
corresponding components of $A_n$ form $A_n^c$, and $u_n$ restricts to a weak equivalence
$A_n^c\to B_n^c$, a disjoint union of weak equivalences. The parts of $A$ and $B$ over $c$ are
the colimits of the $A_n^c$ and of the $B_n^c$, and a sequential colimit of weak equivalences
is a weak equivalence, since homotopy groups commute with such colimits; so $c$ is not bad.
Hence every bad component of $u$ receives a bad component of some $u_n$, and $u$ has countably
many bad components. Finally, over the discrete category on an uncountable set $\Lambda$, the
coproduct of $\Lambda$ copies of the functor $j\colon Q\to P$ of Section~\ref{subsec:wfin} has
the comparison $j\in\Wfin\subseteq\Wctbl$ over every point and uncountably many bad
components, so Loc~(3~bis) fails. By Theorem~B(ii), $\Wctbl$ does not satisfy Loc~(8);
directly, that coproduct is the filtered colimit of the coproducts over the countable subsets
of $\Lambda$.
\end{proof}

\paragraph{Finite calculations.}
The face, arrow and degree calculations for these witnesses can be reproduced with
Python~3 using \texttt{python -I -B d3\_witness\_counts\_check.py}. The program enumerates
the nonempty faces of the suspended polygons and the mixed-arrow sets of the finite
categories, and computes the displayed degree coefficients. The program and its expected
output are publicly available in the
\href{https://github.com/KokunoYumeto/homotopy-and-categories-workbench/tree/main/work/WB-0020/v1/checks}{public computation folder}.
These finite calculations complement the homotopy and accessibility arguments above.

\section{Gluing and filtered colimits give Loc~(3~bis)}\label{sec:positive}

This section proves Theorem~B. Throughout, $W$ is a weak fundamental localizer; by
\cite[Th.~6.1.18]{Cis06}, $\Winf\subseteq W$. For a simplicial set $X$ let $\Delta/X$ be its
category of simplices, and put
\[
V=\{f\colon X\to Y\ \text{in}\ \sSet:\ \Delta/f\in W\}.
\]
We use three facts from \cite{Cis06}. (F1) A map $f$ of simplicial sets is a weak homotopy
equivalence if and only if $\Delta/f\in\Winf$: by \cite[Th.~4.2.15]{Cis06}, $W'\mapsto
\{f:\Delta/f\in W'\}$ is the inverse of the bijection between test localizers of simplicial sets
and fundamental localizers modelable by $\Delta$, and the minimal fundamental localizer $\Winf$
corresponds to the minimal test localizer, the weak homotopy equivalences
\cite[Cor.~2.1.21 and proof of Cor.~4.2.19]{Cis06}. (F2) For every small category $A$ the
natural functor $\Delta/NA\to A$, sending a simplex to its last vertex, lies in $\Winf$
\cite[Th.~4.1.26 and Ex.~4.1.29]{Cis06}. (F3) By (F2), two out of three and
$\Winf\subseteq W$, a functor $u$ lies in $W$ if and only if $Nu\in V$.

By (F1), $V$ contains every weak homotopy equivalence; it satisfies two out of three because $W$
does, and it contains $i$ and $r$ whenever $ri=1$ and $ir\in V$, because $W$ is weakly
saturated.

\begin{lemma}\label{lem:pushout}
If $W$ satisfies Loc~\textup{($6'$a)}, then $V$ is stable under pushout along monomorphisms: if
$k\colon X\to Y$ is a monomorphism in $V$ and $g\colon X\to Z$ is any map, the map from $Z$ to
$T=Y\amalg_XZ$ lies in $V$.
\end{lemma}

\begin{proof}
Let $M=(X\times\Delta^1)\amalg_{X\times\{1\}}Z$ be the mapping cylinder of $g$, with the
monomorphisms $\iota_0\colon X\to M$ (at $X\times\{0\}$) and $\iota_Z\colon Z\to M$, and the
retraction $\rho\colon M\to Z$, so that $\rho\iota_0=g$ and $\rho\iota_Z=\id_Z$. The realization
of $M$ deformation retracts onto that of $Z$, so $\rho$ and $\iota_Z$ are weak homotopy
equivalences. Put $T'=Y\amalg_XM$, formed along the monomorphisms $k$ and $\iota_0$. Then $Y$ and
$M$ are simplicial subsets of $T'$ whose union is $T'$ and whose intersection is $X$.

For a simplicial subset $U\subseteq T'$ the category $\Delta/U$ is the full subcategory of
$\Delta/T'$ of the simplices lying in $U$, and it is a sieve, since the faces and degeneracies of
a simplex of $U$ lie in $U$. So $\Delta/Y$ and $\Delta/M$ form an MV square in $\Delta/T'$ with
intersection $\Delta/X$, and the inclusion of the intersection into $\Delta/Y$ is $\Delta/k\in W$.
Loc~($6'$a) gives $\Delta/M\to\Delta/T'$ in $W$.

The map $T'\to T$ induced by $\id_Y$ and $\rho$ is the pushout of $\rho$ along the monomorphism
$M\to T'$, since $T'\amalg_MZ=Y\amalg_XZ$. In the cofibration category of simplicial sets, with
the monomorphisms as cofibrations and the weak homotopy equivalences, every object is cofibrant,
and the pushout of a weak equivalence along a cofibration is a weak equivalence
\cite[Lemma~1.4.2, p.~18]{RB09}; so $T'\to T$ is a weak homotopy equivalence. The map $Z\to T$ is the
composite $Z\xrightarrow{\iota_Z}M\to T'\to T$, and its image under $\Delta/-$ is the composite of
$\Delta/\iota_Z\in\Winf$, $\Delta/M\to\Delta/T'\in W$ and $\Delta/T'\to\Delta/T\in\Winf$ (by (F1)).
So $Z\to T$ lies in $V$.
\end{proof}

\begin{proof}[Proof of Theorem~B(i)]
Equip $\sSet$ with the monomorphisms as cofibrations and $V$ as weak equivalences. The axioms
CF1--CF4 of a precofibration category \cite[Def.~1.1.1, p.~10]{RB09} hold: the initial object is
cofibrant, monomorphisms are closed under composition, isomorphisms lie in $V$, and isomorphisms
are trivial cofibrations (CF1); two out of three (CF2); pushouts of monomorphisms are
monomorphisms, and those of monomorphisms in $V$ lie in $V$ by Lemma~\ref{lem:pushout} (CF3);
every map $g$ factors as $\rho\iota_0$ through its mapping cylinder, with $\iota_0$ a
monomorphism and $\rho$ a weak homotopy equivalence, hence in $V$ (CF4). $V$ is weakly saturated
in the sense of \cite[Def.~7.2.6, p.~91]{RB09}, as noted above. By \cite[Th.~7.2.7, p.~92]{RB09}, $V$ is
saturated: a map lies in $V$ as soon as it becomes invertible in $\sSet[V^{-1}]$.

Let $u$ be a functor whose image in $\Cat[W^{-1}]$ is invertible. By (F3) the nerve sends $W$
into $V$, so it induces a functor $\Cat[W^{-1}]\to\sSet[V^{-1}]$, and the image of $Nu$ in
$\sSet[V^{-1}]$ is invertible. So $Nu\in V$, and $u\in W$ by (F3).
\end{proof}

\begin{proof}[Proof of Theorem~B(ii), sufficiency]
Assume Loc~($6'$a) and Loc~(8). We show that $V$ is a localizer of simplicial sets in the sense of
\cite[D\'ef.~1.4.1, p.~52]{Cis06}: (L1) two out of three; (L2) every trivial fibration lies in $V$;
(L3) the monomorphisms in $V$ are stable under pushouts and transfinite compositions. (L1) and
(L2) hold since $V$ contains the weak homotopy equivalences. Stability under pushouts is
Lemma~\ref{lem:pushout}. Let $X_0\to X_1\to\cdots\to X_\beta\to\cdots$ ($\beta<\lambda$) be a
transfinite sequence of monomorphisms in $V$, continuous at limit ordinals (the form of \cite[Rem.~1.1.3, p.~4]{Cis06}); we show by induction
that $X_0\to X_\beta$ lies in $V$ for all $\beta\le\lambda$. Successor steps follow from two out of
three. At a limit ordinal $\beta$, the arrow $X_0\to X_\beta$ is the colimit, over the filtered
set of $\beta'<\beta$, of the arrows $X_0\to X_{\beta'}$; the functor $X\mapsto\Delta/X$ commutes
with filtered colimits, because simplices, the maps between them and their relations are finite
data; and Loc~(8) gives $\Delta/X_0\to\Delta/X_\beta$ in $W$.

So $V$ is a localizer of simplicial sets; it is regular \cite[Prop.~3.4.25, p.~157]{Cis06}, and since the
maps $\Delta^n\to\Delta^0$ are weak equivalences it is a test localizer
\cite[D\'ef.~4.2.11, p.~185]{Cis06}. By \cite[Th.~4.2.15 and Rem.~4.2.16, p.~186]{Cis06}, applied with the
inclusion of $\Delta$ into $\Cat$, whose associated functor is the nerve \cite[Ex.~4.1.29, p.~182]{Cis06},
the class $N^{-1}V$ of functors $u$ with $Nu\in V$ is a fundamental localizer. By (F3),
$N^{-1}V=W$.
\end{proof}

\begin{proposition}\label{prop:necessity}
Every fundamental localizer satisfies Loc~\textup{($6'$a)} and Loc~\textup{(8)}.
\end{proposition}

\begin{proof}
Let $W$ be a fundamental localizer. Loc~(8) is \cite[Cor.~4.2.22, p.~188]{Cis06}. The category $\Delta$ is
a $W$-test category \cite[Ex.~4.1.21, p.~180]{Cis06}, so $V=\{f:\Delta/f\in W\}$ is a regular localizer of
simplicial sets \cite[Prop.~4.2.9, p.~184]{Cis06}, and $W=N^{-1}V$ \cite[Th.~4.1.26, p.~181, and
Ex.~4.1.29, p.~182]{Cis06}. For an MV square $X=X_1\cup X_2$, Lemma~\ref{lem:mv} says that
$NX=NX_1\amalg_{NX_0}NX_2$. If $X_0\to X_1$ lies in $W$, then $NX_0\to NX_1$ is a monomorphism in
$V$, so is its pushout $NX_2\to NX$ by axiom (L3) of \cite[D\'ef.~1.4.1, p.~52]{Cis06}, and $X_2\to X$
lies in $N^{-1}V=W$.
\end{proof}

Proposition~\ref{prop:necessity} is the necessity in Theorem~B(ii), which is now proved.

\section{Two further questions}\label{sec:open}

The arguments here leave two related implications undecided. First, can arbitrary
coproduct stability replace filtered-colimit stability in Theorem~B(ii)? Neither
$\Wfin$ nor $\Wctbl$ is stable under arbitrary coproducts, so neither answers this question.
Second, do filtered-colimit stability and accessibility force strong saturation without
gluing? Lemma~\ref{lem:retracts} gives retract closure, but the stronger conclusion is not
established by these arguments. The class $\Wtor$, which fails gluing, is already strongly
saturated and therefore does not separate these properties.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Opus~5.5 (Anthropic) at effort max, and Claude Fable~5.2 (Anthropic) at effort max wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}
\end{document}